\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Prescribed logarithmic limits for additive representations in Erdos problem 66},
 pdfauthor={Chengyi Fang (MathLab, project lead)},pdfsubject={Ordered additive representations and the logarithmic limit}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\calL}{\mathcal L}

\title{Prescribed logarithmic limits for additive\\
representations in Erd\H{o}s problem 66}
\author{Chengyi Fang\\\small MathLab, project lead}
\date{12 December 2026}
\begin{document}
\maketitle

\begin{abstract}
For each real $c>0$ we construct one infinite set $A$ of positive
integers such that the number of ordered representations $n=a+b$
with $a,b\in A$ is asymptotic to $c\log n$ as $n$ tends to infinity
through all integers.
The construction uses a digit for the index of a parabola and
a coloring that separates symmetric pairs at several prescribed
ratios. The resulting finite sets have nearly constant cyclic sums
and admit short descriptions of the lists of labels at each sum.
As the scale grows, two consecutive digits are periodically combined.
During the change the two positions are left unrestricted in the
underlying set and sampled jointly with the leading digits.
A companion Lean~4 proof uses finite probability spaces and
compactness to obtain a single set for the entire tail.
\end{abstract}

\section{Statement and outline}

For $A,B\subseteq\N=\{1,2,\ldots\}$ put
\[
 r_{A,B}(n)=\#\{(a,b)\in A\times B:a+b=n\},\qquad r_A=r_{A,A}.
\]
A diagonal representation counts once. Logarithms are natural.

\begin{theorem}\label{main}
For every $c>0$ there exists $A\subseteq\N$ such that
\[
                         r_A(n)=(c+o(1))\log n
                      \qquad(n\longrightarrow\infty).
\]
\end{theorem}

The question is from Erd\H{o}s~\cite[p.~131]{erdos}.
A two-sided logarithmic bound was known to Erd\H{o}s. The
sublogarithmic construction of Astronage~\cite{astro} gives
limit zero. An earlier MathLab paper~\cite{fang} obtains prescribed
positive asymptotics on long intervals and extensions of sparse
prefixes. Conjectures.io records an earlier Lean verification
credited to JenW1N on 11 December 2026 (UTC)~\cite{jen}.
The target displayed there asks for existence of a nonzero limit.
Here $c$ can be specified in advance. We make no priority claim.
In particular, $0<c<1$ gives a positive-limit counterexample to
the two-summand case of T\'afula's Conjecture~1.6~\cite{taf},
for which~\cite{astro} already gives a zero-limit counterexample.
Adjoining $0$ changes the ordered count by at most two for $n>0$.

We use the parabola method of Cilleruelo, Ruzsa and Vinuesa
and of Cilleruelo, Vinuesa and Zumalac\'arregui~\cite{crv,zum},
the prefix-dependent translations of~\cite{astro}, and the layered
norm coloring of Shi and Dong~\cite{sd}. We give details of the
versions needed here.

\paragraph{The issue at a change of scale.}
Our reference weight is
\[
                      w(x)=\sqrt{\frac{c\log(2+x)}{\pi x}} .
\]
If the inclusion of each large integer were decided independently
at this weight, a fixed large sum would have the right asymptotic mean.
The exponent in a concentration estimate for small relative
error would be too small for a union bound over the integers.
Instead, in a block starting at $X$, with $L=\log X$, we aim for
only $\exp(o(L))$ different concentration tests after truncation
for that block and its neighbor. For earlier blocks we can
afford all targets. We separate a short initial interval and
bound the remaining mean for each target by $\exp(-\Omega(L/d))$,
where $d$ is the slowly growing stage parameter.

\paragraph{Digits and labels.}
A digit is a consecutive group of binary places, interpreted as
one integer. Most digits must belong to prescribed finite sets.
A random decision uses the other digits in full and only a label
on each restricted digit. At a fixed sum, many different pairs of
digits might have the same two labels. Their contributions would
then occur together. Section~\ref{sec:finite} constructs restricted
digits in which the fraction of such pairs can be made arbitrarily
small, while keeping the maximum multiplicity absolutely bounded
and the number of different lists of label pairs small.

For this purpose we store the parabola index in the digit itself.
This fixes the sum of two indices up to a carry. After normalization,
the two possible roots for each pair of indices are then symmetric
about a common center. We can separate all but a small fraction of
these symmetric pairs with the coloring in Section~\ref{sec:color}.
With $m$ fixed slopes and $k=\lceil m^{3/4}\rceil$, each
color costs at most $(\log p)/k^2+O(1)$ in log size. There are
$O(m)$ pairs to describe and $O(k)$ repeated occurrences.
Thus both $m/k^2$ and $k/m$ can be made small.

\paragraph{Two time scales.}
Section~\ref{sec:time} specifies the changes of digits. At any one
change the unrestricted positions have total length $o(L)$ in bits.
Two consecutive blocks have exactly the same restrictions wherever
both are restricted. Over longer periods the partitions into digits
only coarsen. When imposing a new restriction we test it against
the projections of all the past blocks. The weighted projection
estimate of Section~\ref{sec:projection} allows these projections
to have arbitrary sizes. Sections~\ref{sec:near} and~\ref{sec:far}
give the two probability estimates.

\section{Separating simultaneous symmetric pairs}\label{sec:color}

We first record a coloring for ratios coming from a fixed number
field. All constants in this section may depend on the fixed
algebraic data and on $k$. For each of finitely many lists
$r_1,\ldots,r_s$ of nonzero real algebraic numbers suppose
$r_1=1$, the $r_i^2$ are distinct positive rationals, and
$r_i^2$ is a square modulo $p$ for every $i$. We use primes $p$
large enough that all these reductions are defined and nonzero.
The signs of square roots in the residue field do not matter.

\begin{lemma}\label{color}
For each fixed integer $k\ge2$ and all sufficiently large primes
$p$ as above, there is a coloring $C$ of $\F_p$ with at most
$O(p^{1/k^2})$ colors such that, for any of the lists and
$t,z\in\F_p$, $z\ne0$, fewer than $k$ indices satisfy
\[
                    C(t+r_i z)=C(t-r_i z).
\]
\end{lemma}

\begin{proof}
Let $K$ be the multiquadratic field generated by all the ratios.
Choose independent square classes among the positive rationals
$r_i^2$ generating their span, represented by squarefree integers
$n_1,\ldots,n_b$. Use the order $R=\Z[\sqrt{n_1},\ldots,\sqrt{n_b}]$,
with basis the $D=2^b$ squarefree monomials in these radicals.
Indeed, inductively, a nonzero square root of a rational in
the previous field is an eigenvector of every sign change.
The monomials have distinct sign characters, so it is a rational
multiple of just one monomial. Independence excludes a square
root of the next $n_i$ there. Thus the degree doubles and
both choices of the new sign extend each old sign change.
All $n_i$ are squares modulo $p$, so evaluation at a choice of
their roots gives a surjection $\phi:R\to\F_p$. Extend evaluation
to the finitely many denominators needed. We can use the
corresponding signs of the $r_i$ throughout. Orient each pair by
$\phi(r_i)$, since reversing its endpoints preserves equality
of their colors.

\paragraph{Lifts.}
In basis coordinates the kernel $\Lambda$ has index $p$ and
every nonzero vector in it has length $\gg p^{1/D}$. Its field
norm is a nonzero rational integer divisible by $p$, being
the product of all conjugates, and is $O(\|x\|^D)$.
By pigeonholing a box there is also a nonzero element
$u\in\Lambda$ of length $O(p^{1/D})$. The products of $u$ with
the $D$ basis elements are independent lattice vectors of the
same length bound, so the covering radius is $O(p^{1/D})$.

Lift each residue to the integer vector in the Voronoi cell
of zero for $\Lambda$, choosing a closest lattice point by
lexicographic order in case of ties. The convention is translation
invariant under $\Lambda$. The cell is convex since each defining
half-space is open or closed according to the tie convention.
Let $R_0=O(p^{1/D})$ bound the covering radius. Choose one
$T\in\Lambda$ within distance $R_0$ of $(2R_0,\ldots,2R_0)$.
Translate every representative by $T$. The resulting $v(x)$
still satisfies $\phi(v(x))=x$ and has coordinates in
$[0,4R_0]\subseteq[0,C_0p^{1/D}]$. Whenever a midpoint of two lifts has
integer coordinates it is the chosen lift of the midpoint of
the two residues, by convexity and uniqueness.

Choose another prime $\ell$ at which all the $n_i$ split, with
\[
                  \ell\asymp p^{1/(Dk^2)},\qquad
                     \ell^{k^2}>C_0p^{1/D}.
\]
Use $\ell\equiv 1\bmod 8\prod_i n_i$. Throughout, the only
prime-interval input we need is that a fixed reduced class
contains a prime in $(N,CN]$ for all large $N$ and some fixed
$C>1$. This follows from the prime number theorem in progressions.
The companion proof derives the weaker input directly, as
explained in the appendix. Write each coordinate in
$k^2$ base-$\ell$ digits. As preliminary colors record the parity
of each digit and which of $B$ equal subintervals of $[0,\ell)$
it belongs to. Here $B$ is a sufficiently large constant specified
by the inequalities below. There are $O(1)$ such colors.

Suppose that the preliminary colors agree in each of a nonempty
selection of symmetric pairs. Their integer midpoints all equal
$v(t)$ and their digitwise averages are exactly its digits, since
the averages are integers in $[0,\ell)$. Let $d_i$ be their
half-differences of lifts. These have coordinates $O(\ell^{k^2}/B)$
and base-$\ell$ expansions with signed coefficients of magnitude
at most $\ell/(2B)$ obtained by digitwise half-differences.
Fix any selected index $j$. In $R$ one has
\begin{equation}
                   a d_i = A_{ij}d_j,\qquad
                   A_{ij}=a r_i/r_j\in R,               \label{exact}
\end{equation}
where $a$ is a common positive integer clearing denominators.
Indeed the difference belongs to $\Lambda$ and has norm
in Euclidean coordinates $O(p^{1/D}/B)$, less than the lattice
minimum for $B$ large enough. Moreover \eqref{exact} holds
separately in each digit position. After moving all terms to
the left, each signed coefficient in each coordinate is
$O(\ell/B)$, hence smaller than $\ell$ in absolute value.
Successive reductions modulo $\ell$ prove the assertion.

\paragraph{Layered norms.}
Evaluate every vector of $D$ coordinates at a digit position
under all $D$ sign choices of the radicals modulo $\ell$.
The matrix is a sign-character matrix times an invertible
diagonal matrix, so this map is invertible over $\F_\ell$.
For each evaluation we obtain a vector in $\F_\ell^{k^2}$
from the $k^2$ positions. In the selected pairs these vectors
have the form $y\pm s_i h$, where $s_i$ is the evaluation of
$r_i/r_j$, by \eqref{exact}. Their squares $s_i^2$ are distinct
and nonzero for large $\ell$. For at least one evaluation $h\ne0$,
since $d_j\ne0$ and all its digit coefficients have magnitude
less than $\ell$.

Use the polynomial of Shi and Dong~\cite[Sections 3--4]{sd}.
Divide $k^2$ coordinates into blocks of lengths $1,3,\ldots,2k-1$.
On a block of length $b$ take the field norm from $\F_{\ell^b}$
to $\F_\ell$ in a fixed basis, a homogeneous polynomial of degree
$b$ vanishing only at zero. Let $F$ be the sum of these norms.
Record the single value of $F$ for each of the $D$ evaluations.
For an evaluation with $h\ne0$, the polynomial
\[
                  F(y+Th)-F(y-Th)
\]
has degree equal to the length of the largest block on which
$h$ is nonzero, with leading coefficient twice that block's
nonzero norm.
It cannot vanish at $k$ different pairs $\pm s_i$. This proves
the lemma, since the color count is $O(\ell^D)=O(p^{1/k^2})$.
\end{proof}

\section{A weighted projection estimate}\label{sec:projection}

This is the part of the construction used to bound the effect of
a distant block. We detail a variant of the fiber and translation
method of Astronage~\cite[Sections 3--4]{astro}. An upper bound
with a power of the logarithm as loss suffices. Throughout this
section $V=(\F_p^2)^{16}$ and $\sigma_l$ keeps the first $l$ planes.
Take $C\ge1$ and $p$ sufficiently large in terms of $C$.
For $1\le i\le16$ let $F_i\subseteq\F_p^2$ have size at most $Cp$
and meet every affine line in at most $C$ points.

\begin{lemma}\label{proj}
Let at most $(\log p)^6$ nonnegative weights on $V$ be given,
each of mass at most $Cp^{16}$ and with individual values at most
$C$. There is an invertible linear map $U:V\to V$ and there are
functions $f_i:(\F_p^2)^{i-1}\to\F_p^2$ such that for every
weight $w$ and $v\in V$, writing $z=U(v-x)$ in the summand,
\[
  \sum_{x\in V}w(x)
    \ind_{\{z_i-f_i(\sigma_{i-1}z)\in F_i\ (1\le i\le16)\}}
              \ll_C (\log p)^{C_1}
\]
with $C_1=3$.
\end{lemma}

\begin{proof}
In this proof write $A\lesssim B$ if $A\le C'(1+\log p)^{C''}B$,
with $C'$ depending only on $C$ and $C''$ absolute. There are
only a bounded number of steps.

Choose $U$ uniformly among all linear maps from $V$ to itself.
For a nonzero vector its image is uniform, and for two linearly
independent vectors the images are independent and uniform.
Indeed, extend the given vectors to a basis and assign the
images of the basis vectors independently. The expected sum of
squared deviations of the masses in the depth-four fibers
$\sigma_4 U x=y$ from the average is $\le\sum_x w(x)^2$,
by expanding and using that a fixed nonzero difference projects
to zero with probability $p^{-8}$. For depth $l$ the
expected sum of $w(x)w(x')w(x'')$ over ordered noncollinear
triples in common fibers is $\ll_C p^{48-4l}$. This follows by
projecting two linearly independent differences, for which the
probability of two zero prefixes is $p^{-4l}$. The expected
number of nonzero vectors in the kernel is $(p^{32}-1)p^{-32}<1$.
A singular map has at least $p-1$ such vectors, so its probability
is at most $1/(p-1)$.
Put $H=1+\log p$. Use Markov's inequality with $16H^6$ times
each expectation bound, for the variance and the five triple
bounds at depths $7,8,9,11,13$. After union over the weights
and exclusion of singular maps the failure probability is at
most $6/16+1/(p-1)<1$ for $p\ge5$. Fix a successful map. Translation and
negation merely permute the fibers, so this works for $U(v-x)$
simultaneously for all $v$.

The depth-four maximum mass is $O_C(H^3p^8)$. In a fiber of
mass $b$ the noncollinear triple sum is at least
$b(b-C)(b-Cp)$ when $b>Cp$, by choosing the three points
successively. Thus the maximum masses at depths $7,8,9,11$
are bounded by $O_C(H^2)$ times $p^7,p^6,p^4,p^2$, respectively,
by using $b(b-C)(b-Cp)\ge b^3/4$ when $b>2Cp$.
At depth 13 the triple sum is less than one for large $p$.
Each such fiber either has bounded mass or has bounded mass
outside one affine line. Indeed if $b>2C+2$ and every line
omits at least one unit of mass, the triple sum is at least
$b(b-C)>1$. When $b>2C+2$ the line just found contains
at least two points of positive mass. It therefore lies in
the affine fiber. In coordinates $z=U(v-x)$ its first nonconstant
plane is therefore among the last three.

Set the first four shifts equal to zero. For each $w,v$ the
mass surviving these tests is $\lesssim p^{12}$ by the maximum
mass and the number of accepted prefixes. Continue according to
the table, which lists exponents in upper bounds up to $\lesssim$.
\[
\begin{array}{c@{\qquad}rrr}
 \toprule
 l\to l+s &\text{row}&\text{input}&\text{output}\\ \midrule
 4\to7   &8&12&9\\
 7\to8   &7&9&8\\
 8\to9   &6&8&7\\
 9\to11  &4&7&5\\
 11\to13 &2&5&3\\
 13\to16 &0&3&0\\ \bottomrule
\end{array}
\]
For each length-$l$ prefix choose $s$ independent uniform shifts
and use them for every continuation of this prefix, independently
between prefixes. The new mass is a sum of independent row
contributions, one per prefix, with total expected value at most
$(C/p)^s$ times the input. Each contribution is bounded by the
listed row bound. In the last step the first nonconstant remaining
plane on the line gives an injective projection to a planar line,
on which at most $C$ points can pass. The depth-13 estimate
bounds the remaining mass off the line.

For independent contributions in $[0,B]$ of total mean $\mu$,
the probability that their sum exceeds $z>\mu$ is at most
$(e\mu/z)^{z/B}$ by the exponential moment bound. Taking
$z=4e\mu+100B\log p$ preserves the output bound in the table
and permits a union bound over $p^{32}$ targets and all weights,
since the failure probability is at most $4^{-100\log p}$.
The input at depth four is $O_C(H^3p^{12})$. In the first step
the extra $\log p$ on the row bound is absorbed by $p^9/p^8$,
and in the other steps $H^2\log p\le H^3$. Thus each output
costs at most $O_C(H^3)$ times the indicated power of $p$.
Fix a successful choice at each step. This proves the lemma.
\end{proof}

\section{A finite digit with few lists}\label{sec:finite}

In a digit of radix $Q$ use representatives in $[0,Q)$ and put
\[
 R_{D,P}(v)=\#\{(x,y)\in D\times P:x+y\equiv v\bmod Q\},
                    \qquad R_D=R_{D,D}.
\]
A label on $D$ is a function $\tau$ with finite range. Its
\emph{list} at $v$ is the multiset
\begin{equation}
 \calL_v=\{(\tau(x),\tau(y),e):x,y\in D,\ x+y=v+eQ\}.
                                                               \label{list}
\end{equation}
The weight of an entry is its multiplicity. A repeated entry
has weight at least two. When bounding the mass in repeated
entries we include every occurrence.

\begin{proposition}\label{finite}
For each fixed $0<\delta<1/2$ and every sufficiently large $Q$
one can do the following. Given at most $(\log Q)^5$ subsets
$P\subseteq[0,Q)\cap\Z$, choose a labeled set $D$ of digits with
$\lambda=|D|^2/Q$ satisfying
\begin{align}
  1\le\lambda\le C_\delta,\qquad
          |R_D(v)-\lambda|&\le\delta\lambda,              \label{flat}\\
  \#\{\calL_v:0\le v<Q\}&\le Q^\delta .                  \label{few}
\end{align}
For fixed $v$ the pair of labels determines $e$. Each weight is
at most $2^{16}$ and the mass in repeated entries is at most
$\delta\lambda$. Also, for each given $P$, every $v$, and each label
class $D_i$, we have
\begin{align}
 R_{D,P}(v)&\le C_\delta(\log Q)^{C_2}
                                     (1+|P|/\sqrt Q),     \label{old}\\
 R_{D_i,P}(v)&\le C_3\left((\log\log Q)^2+
                              \frac{|P|}{\sqrt Q\,T_Q}\right),\label{hash}\\
 T_Q&=\left\lceil\exp\left(\frac{\log Q}{(\log\log Q)^2}\right)
                                                       \right\rceil .
                                                               \notag
\end{align}
Here $C_2=3$ and $C_3=20$. The constants for fixed $\delta$
are uniform over the supplied sets.
\end{proposition}

\subsection{The index of a parabola as a digit}

We first construct one plane. Let $m$ be a sufficiently large
fixed integer, and $k=\lceil m^{3/4}\rceil$. Take slopes
$u_s=t_0+s$, $0\le s<m$, with $t_0$ a positive integer.
By the Chinese remainder theorem we may give each $u_s$ a
different odd prime divisor greater than $m$, to exponent one,
dividing none of the other slopes. We use sixteen such
progressions, possibly of different lengths. Choose the prime
divisors larger than every length, and require that the other
progressions avoid them, by imposing additional congruences
on the starting integers.

For each plane choose signs $\epsilon_s$ so that
\begin{equation}
      \max_h\left|\sum_{s+t=h}\epsilon_s\epsilon_t\right|
                              \ll\sqrt{m\log m}.          \label{signs}
\end{equation}
For independent fair signs the products on distinct unordered
off-diagonal pairs at fixed $h$ are independent fair signs.
The diagonal contributes at most one, the other terms twice
a sum of at most $m/2$ independent signs. Thus the chance to
exceed $1+4\sqrt{m\log m}$ in absolute value is at most $2m^{-4}$
for one $h$ and less than $4m^{-3}$ for their union.
Let $\chi_p$ denote the quadratic character with $\chi_p(0)=0$.
We can impose $\chi_p(u_s)=\epsilon_s$ simultaneously in all
planes by requiring the prime $p$ to belong to a fixed reduced
arithmetic progression. Indeed take $p\equiv1\bmod 8$ and use
quadratic reciprocity, prescribing the symbols at the distinguished
primes and taking residue one at all other odd slope divisors.

In slope class $s$ use the ordinary points
\[
                   (x,x^2/u_s),\qquad x\in\F_p^\times .
\]
For each pair $s<t$ add $(0,z_{st})$ to class $s$ and
$(0,-z_{st})$ to class $t$. We choose the heights simultaneously.
Put $A_i=1/u_i$ and let $e_q$ run through the signed coordinate
functionals on the vector of heights. Require every nonzero
linear form in the following finite family to be nonzero at $z$,
with all signed coordinates and slope indices allowed.
\[
\begin{gathered}
 e_q,\quad e_q-e_r,\quad e_q+e_r-e_s-e_t,\\
 (A_j-A_l)e_q+(A_l-A_i)e_r+(A_i-A_j)e_s .
\end{gathered}
\]
The number of forms is bounded in terms of $m$, and each proper
kernel contains a fraction $1/p$ of the vectors. This is possible
for all large $p$. The heights are nonzero and distinct, and
the new points are disjoint from the ordinary points by their
first coordinate. For $p>4$ a nonzero formal sum of two signed
coordinates has at most two orders, so a nonzero target receives
at most two ordered patch--patch representations.

If three different coordinates can each supply a patch point
in a mixed representation of $(a,b)$, their signed heights
satisfy $e_q(z)+a^2 A_i=e_r(z)+a^2 A_j=e_s(z)+a^2 A_l=b$.
The three coefficients $A_i,A_j,A_l$ must be distinct. Eliminating
$a^2,b$ contradicts the last family of forms. Thus there are
at most two coordinates, two signs and two orders, and a fixed
patch point determines its ordinary partner. The total increase
at a nonzero target is at most $8+2=10$.
At zero the patch contributes exactly one ordered pair for each
$s\ne t$ and zero for $s=t$. The ordinary points contribute none
there, since no two slopes add to zero for large $p$.
Write $F_s$ for the resulting class, $|F_s|=p+m-2$, and
$F=\bigcup_s F_s$. A line meets each parabola in at most two
points, so it meets $F$ in at most $m(m+1)$ points including
all patches.

Fix a target $(a,b)$ and a prescribed residue of $s+t$ modulo
$m$. We claim that
\begin{equation}
                \sum_{s+t\equiv h\bmod m} R_{F_s,F_t}(a,b)
                         =m+O(\sqrt{m\log m}),           \label{planar}
\end{equation}
where here sums are in the vector space. At zero this was checked.
For ordinary points, temporarily allow the zero abscissa in
each slope. With $u=u_s$, $v=u_t$, $H=u+v$, the first abscissae
satisfy
\begin{equation}
         x/u=a/H\ \pm\ \sqrt{(v/u)(Hb-a^2)}/H .         \label{formula}
\end{equation}
The number of solutions is $1+\epsilon_s\epsilon_t
\chi_p(Hb-a^2)$. At each of the at most two integer values of
$s+t$, $H$ is fixed, so \eqref{signs} applies. Removing origins
at a nonzero target costs at most two ordered solutions since
the nonzero point fixes its slope and the residue fixes the other.
This proves \eqref{planar}, with relative error at most
$\alpha(m)=8\sqrt{\log m/m}+14/m$. At zero at most two pairs
are lost, since $2s\equiv h\bmod m$ has at most two solutions.

Give each patch point an individual label. For ordinary points
record $s$ and the color of $x/u$ as follows. At fixed integer
$s+t$, group the ratios $v/u$ by their quadratic sign.
The grouping is fixed in advance since $\chi_p(v/u)=\epsilon_s\epsilon_t$. Within
each group divide the ratios by any one of them. The resulting
distinct positive rationals are squares modulo $p$, and we take
their square roots as one list in Lemma~\ref{color}. Use all
such lists in that lemma. By \eqref{formula}, when the roots
are distinct in $\F_p$, their normalized abscissae for a
group have the form $t'\pm r_i z$ with the same $t'$ and
nonzero $z$ for the group. Fewer than $k$ pairs in each group
can have the same first label at both roots. Thus at any target
in \eqref{planar} at most $8k$ occurrences belong to repeated
ordered label pairs. Each weight is at most two. In particular
the cost of the color per ordinary point, in natural logarithms,
is at most $(\log p)/k^2+O_{m,t_0}(1)$.

\subsection{Combining the planes}

Use lengths $m_1,\ldots,m_{16}$, put $I=\prod_i m_i$ and
choose large integers $f,B$ depending only on $\delta$.
Write $C_{\rm AP}$ for the integer prime-interval constant for the
prescribed progression and put $K=C_{\rm AP}^{32} B$. Choose $p$ so that
\[
          q=I f(pf)^{32},\qquad B\le Q/q<K .
\]
Indeed, choose $N$ with $KIf^{33}N^{32}\le Q<KIf^{33}(N+1)^{32}$.
For large $Q$ a prime in the prescribed class with $N<p\le C_{\rm AP}N$
works. All $m_i,f,B,K$ are fixed before taking $Q$ large.

In increasing order of significance the radices are
\[
           m_1,\ldots,m_{16},\quad f,\quad
                    \underbrace{pf,\ldots,pf}_{32}.
\]
The first digits store the slope indices $s_i$. The next digit
is unrestricted and will serve as a buffer. Each of the last
32 digits is $x+pj$, $0\le x<p$, $0\le j<f$. The fillers $j$
are unrestricted. Denote the vector of the 32 values $x$ by
$\pi(a)$, using reduction modulo $q$ for all integers $a$.
With any $U,f_i$ as in Lemma~\ref{proj} accept a word if
\begin{equation}
        z_i-f_i(\sigma_{i-1}z)\in F_{i,s_i}\quad
            (1\le i\le16),\qquad z=U\pi(a),              \label{word}
\end{equation}
where $F_{i,s_i}$ denotes the corresponding planar class.
Let $D^0$ be the accepted words modulo $q$. Then
\[
 |D^0|=I f^{33}\prod_{i=1}^{16}(p+m_i-2),\qquad
              \lambda_0=|D^0|^2/q=(1+o(1))I f^{33}.
\]
The formula follows by counting the successive extensions of
each prefix and using invertibility of $U$.

Fix a target modulo $q$. Specify the carry into each of the
32 raw digits, and also the final carry. The raw vector target
is the vector of target low parts minus the incoming bits in
$\F_p$. Apply $U$ to this vector. With two prefixes chosen,
the next planar sum target is determined by subtracting the
two prefix translations. The incoming carry in the slope digits
is determined by the earlier two index strings, so the next
sum of indices is fixed modulo $m_i$. Hence \eqref{planar}
applies at every node of this process, uniformly in all the
preceding choices. The final carry out of the indices need
not be specified in advance.

For a raw digit with target $x_0+pj_0$ let $\xi,\eta$ denote
the incoming and outgoing carries. The low overflow $\Delta$
and the fillers satisfy
\[
         x+x'+\xi=x_0+p\Delta,\qquad
         j+j'+\Delta=j_0+f\eta,\qquad \Delta\in\{0,1\}.
\]
For $\eta=0$ the number of pairs is $j_0+1-\Delta$,
and for $\eta=1$ it is $f-j_0-1+\Delta$. The buffer
digit obeys the same bounds, with $\Delta$ the carry out of
the indices. We bound these counts separately by the intervals
$[j_0,j_0+1]$ and $[f-j_0-1,f-j_0]$, independently of the
low solutions and of the final index carry. Summing the products
over all 33 carry bits gives factors between $(f-1)^{33}$
and $(f+1)^{33}$. This proves, uniformly in the target,
\begin{equation}
 R_{D^0}=\lambda_0\left(1+
        O\left(f^{-1}+\sum_i\sqrt{\log m_i/m_i}\right)+o(1)\right).
                                                               \label{inner}
\end{equation}

Record the index digits, buffer, fillers and planar labels
of the translated-back points in \eqref{word}. At a fixed target
a pair of such labels fixes the carries. The indices and buffer give
the first raw carry, and in each raw digit the filler equation
fixes the two bits $\Delta,\eta$ if consistent,
since $f\ge2$. For each pair of prefixes at most two choices
per plane remain. In particular the total multiplicity is at
most $2^{16}$. If two solutions have identical labels on both
sides, their first different plane must have repeated labels
at the same node. At plane $i$ there are at most $8k_i$
such occurrences per node, $k_i=\lceil m_i^{3/4}\rceil$.
Bounding all other extensions by \eqref{planar} and using the
upper filler bounds shows that the mass in repeated entries
is
\[
                     O\left(\lambda_0\sum_i k_i/m_i\right).
\]
All constants in these two error estimates are absolute for
sufficiently large fixed parameters.

\paragraph{Changing to the required radix.}
Take $D=\{x\in[0,Q)\cap\Z:x\bmod q\in D^0\}$. Record also the
copy index $\lfloor x/q\rfloor$ and the bit $\ind_{\{x\ge Q/2\}}$.
Then
\[
  |D|=(Q/q+O(1))|D^0|,\qquad
          \lambda=(Q/q)\lambda_0(1+O(1/B)).
\]
For target $v\bmod Q$ count separately the ordinary sums
$v$ and $v+Q$. The corresponding first-summand intervals
inside $[0,Q)$ have total length $Q$. Each whole period
of length $q$ gives the count in \eqref{inner} for the
appropriate target, and a remaining interval costs at most
one such count. This proves \eqref{flat} on choosing $B,f$
and all $m_i$ large enough. The two half bits fix the
carry at modulus $Q$, since two fixed halves give sums
in an interval of diameter less than $Q$. At a given
ordinary sum the two copy indices and two inner labels
allow at most $2^{16}$ solutions. Repetitions require
repetitions in the inner labels and their mass is bounded
by summing the previous repeated-mass bound over the whole
and partial periods. Thus we obtain the required bound
$\delta\lambda$. Refining the labels preserves these bounds.

For explicit margins let $\theta=\delta/1000$, and require
$1/B,1/f,\alpha(m_i),8k_i/m_i,(m_i-2)/p\le\theta$ for each $i$.
Put $r=Q/q$. There are at least $r-2$ full periods in total
and at most $r+2$ periods counting partial ones. Dividing by
$r I f^{33}$ puts $\lambda$ between $(1-\theta)^2$ and
$(1+\theta)^{34}$. Hence
\[
 1-85\theta \ \le\
 \frac{(1-2\theta)(1-\theta)^{49}}{(1+\theta)^{34}}\ \le\
 \frac{R_D(v)}{\lambda}\ \le\
 \frac{(1+2\theta)(1+\theta)^{49}}{(1-\theta)^2}
 \ \le\ e^{55\theta}\le 1+110\theta .
\]
Marking one repeated plane gives at most
$16\theta e^{55\theta}\lambda\le32\theta\lambda$ repeated mass.

\subsection{Tests against older sets and counting the lists}

We now choose $U$ and the translations. For each supplied
$P$ give its points equal weight
$\min(1,\sqrt Q/|P|)$, omitting empty sets. Push this weight
forward under $\pi$ and add the translates by
$\{0,1\}^{32}$, with multiplicities. Each resulting weight
has mass $O_\delta(p^{16})$ and maximum $O_\delta(1)$ since
each raw word has at most $(K+1)If^{33}$ antecedents.
The number of tests is at most $(\log p)^6$ for large $p$.
Apply Lemma~\ref{proj} with $F_i=\bigcup_s F_{i,s}$.
For $y\in P$, the vector $\pi(n-y)$ lies in
$\pi(n)-\pi(y)-\{0,1\}^{32}$ by digit subtraction, including
the borrow from the buffer. Ignoring the slope restriction
only increases the count. Taking $n=v$ and $n=v+Q$ and undoing
the scaling proves \eqref{old}.

Append a color chosen independently and uniformly at each
$x\in D$ from $T_Q^2$ possibilities. For a fixed $P,v$ and
appended color the number of hits is binomial with mean
$\mu=R_{D,P}(v)/T_Q^2$, since each $x$ determines $y$.
Write $z$ for the right side of \eqref{hash}, with $C_3=20$.
For sufficiently large $Q$ depending on $\delta$, \eqref{old}
gives $e\mu/z\le T_Q^{-1/2}$ because
$C_\delta(\log Q)^{C_2}=o(T_Q^{1/2})$. Thus
\[
          \PP(\text{hits}>z)\le (e\mu/z)^z
                     \le T_Q^{-z/2}\le Q^{-10}.
\]
A union bound over at most $(\log Q)^5 Q T_Q^2$ tests gives
\eqref{hash} for every appended color alone, hence also for
each refined class. Fix such a realization.

It remains to check \eqref{few}. To describe the final list at
$v$ we give the trees of planar labels, without storing the
coordinates. Use one tree per carry string and any fixed order
of the choices at each node. At depth $i-1$ there are
at most $\prod_{j<i}(2m_j)$ nodes by \eqref{planar}.
At each such node there are at most $2m_i$ children. For each
child record the two planar labels including indices. This
costs at most $2(\log p)/k_i^2+O_\delta(1)$ in logarithmic
size per child. The label of a patch point has bounded cost
for fixed $m_i$. At the leaves it suffices to specify the
list of allowed completions by buffer, fillers, halves and
copy indices, with the two appended colors and the carry.
This finite record has length bounded in terms of the fixed
parameters, apart from the cost per appended color.
To reconstruct the list we only need the outcomes of undoing
$U$, testing low overflows and truncating the last copy.
We use two inner targets, for
$v,v+Q$, and at most $2^{33}$ strings each. Hence the log
of the number of possible records is at most
\[
    C\log p \sum_{i=1}^{16}
       \left(\prod_{j<i}2m_j\right)\frac{m_i}{k_i^2}
                         +O_\delta(1+\log T_Q)
\]
with $C=2^{36}$ (two targets, $2^{33}$ strings, at most $2m_i$
children and two labels per child). Choose the $m_i$ successively, taking
each so large compared with all preceding ones that the
coefficient of $\log p$ is below $\delta/2$ in total.
For each allowed completion at a leaf the two appended colors
cost at most $4\log T_Q$. The number of leaves and the number of
completions per leaf are bounded in terms of $\delta$ alone.
Thus the last term is
$o(\log Q)$ with these parameters fixed, even after the color
refinement used for \eqref{hash}.
The bounds on $\lambda$ follow from the size formulas.
This proves Proposition~\ref{finite}.

\section{The changing digits and the random set}\label{sec:time}

Use dyadic intervals of bit positions $[a,b)$ with bit zero
the least significant. The digit on these positions has radix
$2^{b-a}$. A restricted digit uses Proposition~\ref{finite}.
A free digit allows every value in the support. Sampling will
use the entire value of this digit.

\subsection{Schedule}

For each sufficiently large integer $k$ divide
$[2^k,2^{k+1}]$ on the axis of bit positions into $d_k$
equal steps, of length $h_k=2^k/d_k$. Here $d_k\ge8$ is
a power of two tending to infinity as slowly as necessary.
It either stays the same or doubles at the next $k$, with at
least three unchanged steps in $k$ between doublings.
Enumerate the successive endpoints without duplication as
$b_j$, and put $X_j=2^{b_j}$. We call the $d_k$ stages
starting at $b_j\in[2^k,2^{k+1})$ epoch $k$ and use at stage $j$
the integer interval
\[
                          [X_j,X_{j+1}).
\]
We describe only the tail of the construction. We may seed
the first epoch with a preceding grid of the same parameter
$d_k$, so that $b_{j-2}$ is always defined. Initial integer
intervals before the construction are left empty. At the
first stage all initial lower digits outside the merger
receive restrictions from the same finite proposition, with
no earlier stages to test.

In stage $j$ the top positions, from $b_{j-2}$ upwards, are
free. The lower positions $[0,b_{j-2})$ are restricted, except
during a merger as described below. Each new interval
$[b_{j-3},b_{j-2})$ entering the lower positions receives
a fresh restriction. Once imposed, a restriction is retained
unchanged until its digit is merged.

At the start of epoch $k$ the positions $[0,2^k)$ are
partitioned into pieces of length $h_{k-1}$, counting the last
two pieces still in the free top. This is the initial partition
for the seed as well. If $d_k=2d_{k-1}$, these pieces already
have length $h_k$ and we do no mergers in this epoch. If
$d_k=d_{k-1}$, there are $2d_k$ such pieces. Pair them
consecutively from the bottom. At the $r$th stage of this
epoch, $1\le r\le d_k$, merge the $r$th pair. In that stage
the whole pair forms a single free digit, and from the next
stage it is one newly restricted digit. The last pair enters
the lower positions before its merger, since $d_k\ge8$.
The last merger takes effect at the first stage of the next
epoch. Together with the new pieces above $2^k$ this gives
the claimed partition inductively. More explicitly, write
$h=h_k$ and $g=h_{k-1}$. The top cut at steps $1,2$ and $r\ge3$
is respectively $2^k-2g$, $2^k-g$ and $2^k+(r-3)h$.
In a merger epoch $g=h/2$, so $[(r-1)h,rh)$ lies below
the cut at step $r$, including at both ends of the epoch.

We use the following consequences.
\begin{enumerate}
\item In any two consecutive stages, all positions below the
higher of the two top cuts divide into common restricted digits
and intervals where at least one side is free. The latter
have total length $O(h_k)$ and consist of a bounded number
of digits after subdividing at the two stages' boundaries.
No common restricted digit is split. This follows because
every merger has one intervening free stage, and consecutive
mergers use disjoint intervals.
\item For any earlier stage $i<j$, a restricted digit of $i$
that meets a lower digit of $j$ lies entirely inside it. The
partition below the moving top only coarsens. While a pair
is free its two former parts are already considered one digit.
Old free top positions may be cut anywhere.
\item With $L=\log X_j$ and $d=d_k$, there are at most $4d$
lower digits, each with log radix comparable to $L/d$.
Consecutive log gaps are also comparable to $L/d$.
A restricted digit in use was created in one of the epochs
$k-2,k-1,k$, up to the initial seed. Indeed in an epoch with
no doubling all pieces below its starting position are merged,
and doublings are isolated.
\end{enumerate}

\paragraph{Parameters.}
For a digit created in epoch $k$ use
\[
                   \delta_k=\exp(-\exp(d_k^3)).
\]
Choose the schedule so slowly that $d_k\le\log\log L$ for
large $L$ and all thresholds of Proposition~\ref{finite} are
met at creation. We can in addition require all the constants
$C_{\delta_k}$ there to be at most $\log L$.
In detail, for a proposed fixed power of two $d$ choose the
threshold $Q_0$ and constant for $\delta=\exp(-\exp(d^3))$
in Proposition~\ref{finite}. Wait to use $d$ until
$2^{2^{k-1}/d}\ge Q_0$ and the constant is below
$\log(2^k\log 2)$. Even a new digit from the preceding
epoch's step length has at least this radix. We can also
delay until $d\le\log\log(2^k\log 2)$ and the spacing between
doublings holds. These are finitely many conditions for each
$d$ and remain true as $k$ increases. The same bounds, with
an absolute factor if necessary,
hold for all current digits. Each current digit has creation
parameter at least $d/4$. Its tolerance is therefore at most
$\delta_*$, where
\begin{equation}
 (\log L)^{O(d)}=L^{o(1)},\qquad
  \delta_*:=\exp(-\exp((d/4)^3)),\qquad
  \frac{\log(1/\delta_*)}{2^{C d}}\longrightarrow\infty
                                                               \label{slow}
\end{equation}
for every fixed $C$. The same estimates apply when two neighboring
stages are considered together, since there is at most one doubling
in the relevant epochs.

\subsection{Supplying the older sets}

Let $S_j$ denote the support at stage $j$, consisting of the
integers in its interval satisfying all its restrictions.
We specify the tests at creation of a digit of radix $Q$.
For every previous stage $i$ and each dyadic interval
$[Y/2,Y)\subseteq [X_i,X_{i+1})$, extend the old support to
$[0,Y)$ using the same restrictions. Thus the positions from
$\log_2 Y$ upwards are zero. Project this extended support to
the new digit to give $P$. Include also $P^0$, obtained by
setting every old free bit to zero. The possible older words
with these free bits assigned any prescribed values give a
translate of $P^0$. The coarsening property ensures that
earlier restricted digits occur whole in these projections.
There are at most $L/\log 2$ earlier dyadic intervals.
Even counting both tests per interval and one extra test,
$2L/\log 2+1\le(L/(4d))^5\le(\log Q)^5$ for large $L$.

For a digit already present and an earlier stage after its
creation, the digit has the same restriction whenever both
stages use it as a restricted digit. Then use \eqref{flat}
directly. One can also include the test
\begin{equation}
                [0,2^{\lfloor(\log Q)^{0.95}\rfloor})
                                                        \label{tinytest}
\end{equation}
at each creation, as we do below. All sets and labels for the
entire schedule are fixed before the random sampling.

\subsection{Sampling}

At stage $j$ write
\[
 M_j=X_{j-2},\quad F_j=\prod_{Q\ {\rm restricted}} Q,\quad
 \Lambda_j=\prod_{Q\ {\rm restricted}}\lambda_Q,\qquad
 \rho_j=\prod_{Q\ {\rm restricted}}\frac{|D_Q|}{Q}
                  =\sqrt{\Lambda_j/F_j}.
\]
Products run over digit positions, even if radices coincide.
Here $1\le\Lambda_j\le L^{o(1)}$ by \eqref{slow}.
Index the Bernoulli variables on $S_j$ by the entire top
$a=\lfloor x/M_j\rfloor$, the entire free merger digit if present,
and the labels on all restricted digits. Use independent variables
for distinct tuples and for different stages. Select $x\in S_j$
precisely when its variable equals one, with probability
\begin{equation}
        p_j(x)=w(M_j a)/\rho_j
           =(1+o(1))w(x)/\rho_j .                        \label{sample}
\end{equation}
The error is uniform because $M_j/X_j\le \exp(-\Omega(L/d))$.
Also $F_j\le M_j$, so the probabilities are at most
$\exp(-\Omega(L/d))$. We can start sufficiently late to ensure
feasibility. Let $A_j$ be the selected part and $A=\bigcup_j A_j$.

\section{Pairs in the same or neighboring stages}\label{sec:near}

We will show that almost surely, uniformly in $n$, for $i=j$
or $i=j-1$,
\begin{equation}
   r_{A_i,A_j}(n)=
    \sum_{\substack{X_i\le x<X_{i+1},\ X_j\le y<X_{j+1}\\x+y=n}}
                    w(x)w(y)+o(L),\qquad L=\log X_j .     \label{near}
\end{equation}
The orientation in this formula is fixed. For $i=j$ both
orders count. We use two simple counting facts about independent
zero-one variables.

\paragraph{Edge tests.}
Suppose a finite simple graph has independent Bernoulli variables
at its vertices with parameters $p_v$. An edge is present if
both ends are selected. Write
$\mu=\sum_{\{u,v\}}p_up_v$ and
$\Delta=\max_u\sum_{v\sim u}p_v$.
The expected number of ordered pairs of different present edges
is at most $\mu(\mu+2\Delta)$, by separating disjoint pairs and
pairs having a common vertex. The probabilities of a matching or
star of $t\ge2$ present edges are at most, respectively,
\begin{equation}
                 \frac{\mu^t}{t!},\qquad
                 \frac{2\mu\Delta^{t-1}}{t!}.             \label{star}
\end{equation}
For the star bound sum $p_u(\sum_{v\sim u}p_v)^t/t!$ over
the centers. If neither configuration is present, the endpoints
of a maximal matching cover all edges, so there are fewer than
$2t^2$ distinct edges. We will control weights separately.

\subsection{Whole columns and the mean}

Use the common cut $M=M_j\ge M_i$. Partition both stage
intervals into whole columns $[Ma,M(a+1))$. All endpoints
are multiples of $M$ and all $a$ are at least
$\exp(\Omega(L/d))$. The restrictions on either side repeat
with period $M$. Write $n=Ms+v$ with $0\le v<M$.
For a given top-column pair $a,b$ the required lower sum
is $v+eM$ with $a+b=s-e$, $e=0,1$.

The total cyclic count of lower pairs from the two supports,
using both carries, is
\begin{equation}
                    (1+o(1))M\rho_i\rho_j.               \label{cycmean}
\end{equation}
To check this, go from the least significant digit upwards.
For a common restricted digit the number of pairs at its target
minus the incoming carry, modulo its radix, is
$(1+O(\delta_*))\lambda_Q$. Where one side is free, the number
is exactly the size of the other side's digit set, and if both
are free it is the radix. Use the finer subdivision where
a free digit faces several restricted ones. Since the bounds
hold for either incoming carry, backward induction multiplies
them when the final carry is unrestricted. The product is
\eqref{cycmean}, by $d\delta_*=o(1)$. More precisely, at digit
target $t$ and incoming bit $\xi$ use the list at
$(t-\xi)\bmod Q$. Its entry with carry $e'$ has actual outgoing
bit $e'+\ind_{\{t=0,\ \xi=1\}}$. In the exceptional case
$e'=1$ would require the two digits to sum to $2Q-1$, which
is impossible.

First assign the product weight $p_i(x)p_j(y)$ to every
supported representation, including when the same variable
would occur twice. On a common column the one-site parameters
are $(1+o(1))w(Ma)/\rho_i$ and $(1+o(1))w(Mb)/\rho_j$.
Each column pair therefore contributes at most
\begin{equation}
    O(M w(Ma)w(Mb))\ll L/\sqrt{ab}
                      \le \exp(-\Omega(L/d)).            \label{smallpair}
\end{equation}
The sum of these majorants for $a+b=s$ or $s-1$ is $O(L)$
by $\sum_{a=1}^{s-1}1/\sqrt{a(s-a)}=O(1)$.
For each $a$, the two possible $b$ differ by one and their
weights agree to relative error $o(1)$ if both occur.
At most two $a$ have only one of them in range, costing
$o(L)$ by \eqref{smallpair}. Hence \eqref{cycmean} gives
the right side of \eqref{near} up to $o(L)$, since the same
comparison for unrestricted integers uses cyclic count $M$.
This computation uses the given orientation, including both
orders at $i=j$.

\subsection{The weighted graph for one column pair}

For $i=j$ keep the pairs of columns $a<b$ and double the result
afterwards. The equal-column case will be addressed separately.
For $i<j$ keep the given orientation. At fixed $n,a,b$, draw
an edge between the two variables of every supported representation,
combining parallel edges and recording their multiplicity.
The vertex sets of distinct columns on the same side are disjoint,
since the entire top of that stage is used.

An ordered pair of variables specifies all the free digits on
each side and the labels on all common restricted digits.
At a position where either side is free, the free value,
target and incoming carry determine its partner and the outgoing
carry. At a common restricted digit the labels fix the outgoing
carry by Proposition~\ref{finite}. Thus the weight of an edge
is at most
\[
                         G=2^{C d}
\]
for an absolute sufficiently large $C$. If the weight is greater
than one, some common digit must use a repeated entry. The
cyclic mass of all lower pairs with such an entry, before
specifying the final carry, is at most
\[
                       O(d\delta_* M\rho_i\rho_j).
\]
Indeed, mark the digit and replace its upper bound in the product
proof of \eqref{cycmean} by $\delta_*\lambda_Q$, then sum over
the mark. Using the same majorants as in \eqref{smallpair},
the total expected weighted contribution of edges of weight
greater than one over neighboring-stage column pairs and
distinct columns of one stage is $O(d\delta_* L)$. Within one
column the two orders can give a weight of two even if the
oriented multiplicities are one. We handle that column separately.

For the unweighted graph in a column pair, we have, uniformly,
\begin{equation}
                \mu,\Delta\le \exp(-\Omega(L/d)).        \label{smallgraph}
\end{equation}
For $\mu$ use \eqref{smallpair}. Fix a vertex on one side and
let the opposite stage be $l$. Its free positions below $M$
have product of radices $M/F_l$. At common restricted digits
we may use the upper bound $2\lambda_Q$ on all solutions.
Where the opposite side is free and the fixed side is restricted,
the number of choices is at most $\sqrt{Q\lambda_Q}$, from
the restricted side. A free value on the fixed side gives
at most one partner. Multiplication bounds the number of
neighbors by $L^{o(1)}\sqrt{M/F_l}$. The parameter of an
opposite variable in column $b'$ is at most
$O(\sqrt{L F_l/(M b')})$. This proves the second inequality
of \eqref{smallgraph}. In an equal-column self test, after
removing loops and identifying reversals, the same bounds
hold with an extra factor at most two.

\paragraph{Equal columns.}
At most one self column can pair with itself for each $n$.
The number of actual representations using the very same
variable twice is at most $L^{o(1)}$. Indeed the free digits on
both sides must agree, so there are at most two choices per free
digit given an incoming bit, while a restricted digit gives
at most $2\lambda_Q$. This deterministic bound suffices
even though such representations have one-site probability
in place of the product. Nonloop edges in this test have
weight at most $2G$ after identification of the two orders.
We will bound their total with \eqref{star}.

\subsection{Simultaneous concentration}

For a fixed target and fixed $e$, the column pairs under
consideration are disjoint in variables. For self pairs we
use only $a<b$. We first remove the occasional multiple
hits in a single pair of columns, and for this step can afford
a union bound over all actual integers $n$.

Take $t=\lceil L^{1/5}\rceil$. By \eqref{smallgraph} and
\eqref{star}, except with probability at most
$\exp(-\Omega(t L/d))$ per column pair, fewer than $2t^2$
distinct edges are present. This also treats the nonloops
in an equal-column test. For fixed $n,e$, summing the
probabilities of at least two distinct edges over the column
pairs costs at most
\[
           \sum_{a,b}\mu_{ab}(\mu_{ab}+2\Delta_{ab})
                              \le \exp(-\Omega(L/d)),
\]
since $\sum\mu_{ab}=O(L)$. By independence between these
column pairs, the probability that $t$ or more such pairs
have multiple hits is at most $\exp(-\Omega(t L/d))$.
Only $0\le n<2X_{j+1}$ can give nonzero counts. There are
at most $\exp(O(L))$ choices of the target and column indices.
These failure bounds are summable over $j$.
Consequently discarding all pairs with multiple hits, and the
equal-column test, costs at most $O(G t^3)+L^{o(1)}=o(L)$
almost surely, uniformly for large $j$.
In expected product weight the cost is also $o(L)$, by the
displayed bound times $G$ and \eqref{smallpair}. Indeed if $N$
distinct edges are present in a column pair, the weight removed
by the multiple-hit rule is at most $G N(N-1)$, also when $N=0,1$.

Define a variable for every distinct-column self pair and
every cross-stage column pair, equal to its edge weight if
exactly one edge is present and zero otherwise. We do not
condition on the preceding high probability event. For fixed
$n,e$ these variables are independent over the disjoint column
pairs. Their simultaneous
tests can now be counted economically. Record the top sum $s$,
the entire target on positions below $M$ where at least one
side is free, and for each common restricted digit the two
lists \eqref{list} at its target with incoming zero and one.
Record also whether the target digit is zero for the carry
adjustment. The number of records is at most
\begin{equation}
               \exp(O(L/d)+O(\delta_* L)+O(d))
                                    =\exp(o(L)).         \label{records}
\end{equation}
Indeed the free or exceptional positions have $O(L/d)$ bits
in total, and \eqref{few} applies elsewhere. This information
determines the actual weighted graphs on the actual variable
indices. At a common digit the labels and outgoing carry are
on the list. At other positions enumerate the actual free values
and use the fixed label functions on any restricted partners.
The top of stage $i$ below the common cut, if present, is among
these free values. Hence all tests with the same record give
identical random sums.

For each $e$, take separately the part of this sum coming from
single hits of weight one and the part from single hits of larger
weight. The contributions of weight one have total mean $O(L)$,
so for fixed $\epsilon>0$ the probability of deviation by
$\epsilon L$ is at most $2\exp(-\Omega_\epsilon(L))$
by Bernstein's inequality. For the larger weights the variables
are bounded by $G$, with total mean $O(d\delta_* L)$.
The exponential estimate used in Lemma~\ref{proj} bounds
the probability of total at least $\epsilon L$ by
\[
               \left(\frac{C'\,d\delta_*}{\epsilon}\right)^{
                                                      \epsilon L/G}.
\]
By \eqref{slow} this is $\exp(-\omega(L))$.
After \eqref{records} both bounds are summable, since in epoch
$k$ there are $d_k$ stages and $L\asymp 2^k$. Apply
Borel--Cantelli for a countable sequence of $\epsilon$
tending to zero. Combining the carries, restoring the second
order of distinct self columns, and using the mean calculation
proves \eqref{near}.

\section{Contributions from more distant stages}\label{sec:far}

We prove almost surely, uniformly in $n$,
\begin{equation}
             \sum_{i\le j-2} r_{A_i,A_j}(n)=o(L).
                                                         \label{far}
\end{equation}
Only $X_j\le n<2X_{j+1}$ need be tested. We can now pay
for $\exp(O(L))$ different tests. The proof below uses only
\eqref{flat}, \eqref{old}, \eqref{hash} and the coarsening
of the partition. We distinguish two sizes of losses, writing
\[
       B_L=L^{O(d)}=\exp(o(L^{0.1})),\qquad
       P_L=(\log L)^{O(d)}=L^{o(1)}
\]
for factors that may change between occurrences.
An unrestricted application of \eqref{old} costs a power of
$\log Q=O(L)$ per digit. Once a later label is fixed,
\eqref{hash} reduces the additive cost to a power of
$\log\log Q=O(\log L)$. This difference matters for the
weight of a single edge.

\subsection{A count with and without fixed variables}

Fix $i\le j-2$ and dyadic intervals $[Y/2,Y)$ and $[Z/2,Z)$
in stages $i$ and $j$, respectively. Put
\[
 U=Y/F_i,\qquad V=Z/F_j,\qquad
        W=Z/M_j,\qquad W_0=\max(1,Y/M_j).
\]
Here $U,V$ are the numbers of free strings when both support
intervals are extended down to zero. The selections on the
original two intervals have probabilities bounded above by
$O(\sqrt{L/U})$ and $O(\sqrt{L/V})$. A variable belongs to
just one dyadic interval, since the whole top is specified.
We have
\begin{equation}
       \frac{W_0}{W}=\frac{\max(M_j,Y)}Z
                  \le X_{j-1}/X_j\le\exp(-\Omega(L/d)).
                                                         \label{gap}
\end{equation}
It is important here that the later stage still has a long
free top.

Consider the bipartite weighted graph of all supported pairs
$x+y=n$ in these intervals, with variables on the two sides.
As before, combine equal edges. The following bounds count
actual representations, including their weights. Put
$T_{\min}=\min T_Q$ over the restricted digits of stage $j$,
with the minimum of an empty family taken to be infinity.
Since $L/(4d)\le\log Q\le L/d$ at every lower
position, for large $L$ we have
$\log T_{\min}\ge L/(4d(\log L)^2)\ge L^{0.96}$.
\[
\begin{array}{ll}
\toprule
  \text{variables specified}&\text{upper bound}\\ \midrule
  \text{neither} &B_L\sqrt{UV W_0/W}\\
  \text{one fixed at stage }i &B_L\sqrt{V W_0/W}\\
  \text{one fixed at stage }j &P_L(1+\sqrt U/T_{\min})\\
  \text{both}                 &P_L\\
\bottomrule
\end{array}                                                \tag{*}
\]

Here is a digitwise verification. Enlarge both intervals down
to zero for counting, and process the lower digits of stage
$j$ and its entire top as separate positions. The earlier
restricted digits below the old top are never cut by any
of these boundaries. In one lower position of radix $Q$ write
$u$ for the number of possible older free strings within that
position. Bits of the older word above $Y$ (positions at or
above $\log_2 Y$) are fixed to zero. The old projection $P$
has size at most $K_Q\sqrt{Q u}$ because each older restricted digit
of radix $q'$ contributes $\sqrt{q'\lambda_{q'}}$, each free
bit contributes two, and the remaining bits are fixed. Here
$K_Q$ is the product of $\sqrt{\lambda_{q'}}$ over precisely the
older restrictions contained in this position, indexed by
position even for equal radices. In particular
$\prod K_Q=\sqrt{\Lambda_i}\le(\log L)^{2d}$.
With the old variable specified the free bits are fixed and
we can use $K_Q\sqrt Q$ instead, ignoring the old labels.

For explicit local factors set $b=L^5$ and $r=40(\log L)^2$.
At a later restricted position the four bounds in the order
of $(*)$, for either incoming carry, are
\[
 bK_Q\sqrt u,\qquad bK_Q,\qquad
 rK_Q(1+\sqrt u/T_Q),\qquad rK_Q .
\]
For a new restriction use \eqref{old} in the first two cases
and \eqref{hash} in the last two, since a fixed later variable
prescribes the label. Test against $P$ when the older variable
is free to vary, and against $P^0$ with a shifted target when
it is specified. Indeed $|P^0|\le K_Q\sqrt Q$, $K_Q\ge1$,
$C_\delta\le\log L$ and $\log Q\le L$. For a restriction
unchanged since stage $i$, $u=1$ and all four counts are bounded
by $2\lambda_Q$ directly by \eqref{flat}.

In a free lower position the bounds are $K_Q\sqrt{Qu}$,
$K_Q\sqrt Q$, $1$, $1$. Use the size of the old projection
unless the later value is fixed, when the old digit is determined.
For the entire later top $u=W_0$. Its four bounds are
$W_0,1,1,1$, since the old top takes values below $W_0$
and is fixed by the older variable. We may enlarge the first
two bounds to $\sqrt{W_0u}$ and $\sqrt{W_0}$.
The product of the $u$ over the positions including the top
is $U$. The product of radices of the later free lower digits
is $V/W$. Finally,
\[
      \prod_{\text{later restricted}}(1+\sqrt u/T_Q)
                   \le 2^{4d}(1+\sqrt U/T_{\min}),
\]
by expansion. Multiplying proves $(*)$. In these products
one charges the old digit sizes only once, since the old
restricted digits in different positions are disjoint. Even
allowing $5d$ positions and $2r\le(\log L)^5$ for large $L$,
the first two coefficients are at most $L^{27d}$ and the last
two at most $(\log L)^{27d}$. Neither exponent depends on
the target or the age of the earlier interval.

\subsection{Uniform tails}

Use all the older dyadic intervals with $\log Y\ge L^{0.8}$
in a single graph against the entire later stage. By the
first line of $(*)$ and \eqref{gap}, after multiplying by
the two one-site probabilities and summing over at most
$O(L^2)$ choices of intervals, we have
\[
                     \mu\le\exp(-\Omega(L/d)).
\]
For instance the per-interval bound on $\mu$ is
$O(B_L L\sqrt{W_0/W})$. The second line gives
$O(B_L\sqrt{L W_0/W})$ for the sum of opposite parameters
at any fixed earlier vertex, also exponentially small after
summation. At a later vertex the third line multiplied by
$O(\sqrt{L/U})$ gives
\[
                 O\left(P_L\sqrt L\left(
                         U^{-1/2}+T_{\min}^{-1}\right)\right).
\]
Since $Y\ge \exp(L^{0.8})$ and $Y\le X_{i+1}$, the old
scale satisfies $\log X_i\ge(8/9)\log Y$, as each epoch
has at least eight steps. Write $d_i'$ for its epoch parameter.
The preceding two log gaps are each at least
$(\log X_i)/(4d_i')$, including across an epoch boundary.
Since $d_i'\le d$, for large $L$,
\[
 \log U\ge\log(X_i/X_{i-2})
 \ge\frac{\log X_i}{2d_i'}\ge\frac{4L^{0.8}}{9d}\ge L^{0.78}.
\]
The bound on $T_{\min}$ now gives
$\Delta\le\exp(-L^{0.75})$, even after summing over all
the older intervals. The fourth line of $(*)$ bounds each
edge weight by $P_L$ because each pair of variables belongs
to just one pair of dyadic intervals.

Apply \eqref{star} with $t=\lceil L^{2/5}\rceil$.
The probability of a matching or star of this size is at
most $\exp(-\Omega(L^{1.15}))$. Thus except on a summable
event, uniformly in $n$ the contribution is at most
$2t^2 P_L=L^{4/5+o(1)}$.

For all remaining earlier intervals together the older
argument is less than $\exp(L^{0.8})$. Ignore its selection.
At fixed $n$, at most $\exp(L^{0.8})$ later variables can
be involved, each with probability $\le\exp(-\Omega(L/d))$.
Since they are independent, the chance that at least
$\lceil L^{1/5}\rceil$ are selected is at most
$\exp(-\Omega(L^{1+1/5}/d))$.
Each such variable can account for only $P_L$ actual pairs.
Indeed the lowest digit of the later stage has log radix
comparable to $L/d$. If free it fixes the smaller argument
uniquely. If restricted, use \eqref{tinytest}, which contains
all the smaller arguments and has size below $\sqrt Q$,
and apply \eqref{hash} for the prescribed
label. Each smaller argument determines the entire larger
one by subtraction from $n$, so no top multiplicity is lost.
This gives the bound even without old support restrictions.
The probability estimate permits all
targets and summation over $j$. Thus the two ranges together
contribute at most $L^{4/5+o(1)}$ for all targets simultaneously,
proving \eqref{far}.

\section{The full tail}\label{sec:tail}

\begin{proof}[Proof of Theorem~\ref{main}]
Fix an outcome satisfying \eqref{near} and \eqref{far}.
These statements hold on a common event of probability one.
For $X_j\le n<X_{j+1}$ the larger summand is at least $n/2$,
so for large $j$ its stage is $j$ or $j-1$.
Use \eqref{near} in each of these two stages for its self
count and its count against its immediate predecessor,
doubling the latter. The four retained terms are
\[
 r_{A_j}(n)+2r_{A_{j-1},A_j}(n)
 + r_{A_{j-1}}(n)+2r_{A_{j-2},A_{j-1}}(n).
\]
All remaining actual counts are $o(L)$
by \eqref{far}, since $\log X_{j-1}\sim L$. In the deterministic
convolution the corresponding remote terms, including the
omitted initial segment, have one argument below $X_{j-1}$.
Their total is
\[
             O_c\big(\log n\sqrt{X_{j-1}/n}\big)=o(L)
\]
by summing $x^{-1/2}$ at the smaller end. Hence
\[
 r_A(n)=\sum_{x=1}^{n-1}w(x)w(n-x)+o(\log n)
                         =(c+o(1))\log n.
\]
For the last equality restrict first to
$\alpha n\le x\le(1-\alpha)n$, use the Riemann integral
of $1/\sqrt{t(1-t)}$, and then let $\alpha$ tend to zero.
The two removed tails cost $O_c(\sqrt\alpha\log n)$ and
the full integral is $\pi$ by $t=\sin^2 u$.
\end{proof}

For unordered pairs let $u_A(n)$ and $u_A^{<}(n)$ count the
pairs with $a\le b$ and $a<b$, respectively. Then
\[
 2u_A(n)=r_A(n)+\ind_{\{2\mid n,\ n/2\in A\}},\qquad
 u_A^{<}(n)=r_A(n)-u_A(n).
\]
Applying Theorem~\ref{main} with $2c$ gives limit $c$ for both.
Taking $c=1$ in the ordered version gives the original
nonzero-limit assertion. Each set so obtained is infinite, since
a finite set represents no integer above twice its maximum.

\appendix
\section{The finite-experiment proof in Lean}\label{sec:lean}

The formal proof has the statement of Theorem~\ref{main}, with
the positivity of every element of the set made explicit. It uses
the finite digit of Proposition~\ref{finite}. Here we describe
the choices in the formal proof where there is more than one way
to carry out a step. In particular, only finite probability spaces
are needed. This gives a second way of passing from the simultaneous
bounds to one infinite set.

\subsection{Arithmetic inputs}

For a fixed reduced class modulo $q$ we recall why a bounded
multiplicative prime interval suffices without using a full prime
number theorem. Let $\Lambda$ here denote the von Mangoldt
function. For a nonprincipal character $\chi$ the partial sums of
$\chi$ are bounded by periodicity and zero mean over a period.
Partial summation gives
\[
 \sum_{m\le x}\frac{\chi(m)}m=L(1,\chi)+O_q(1/x),\qquad
 \sum_{n\le N}\frac{\chi(n)\log n}n=O_q(1).
\]
Expanding $\log n=\sum_{d\mid n}\Lambda(d)$ shows that the
second sum equals
\[
 L(1,\chi)\sum_{d\le N}\frac{\chi(d)\Lambda(d)}d+
 O_q\left(\frac1N\sum_{d\le N}\Lambda(d)\right).
\]
Chebyshev's upper bound and $L(1,\chi)\ne0$ therefore bound
the twisted sums uniformly in $N$. For the principal character
the increment over $(N,C_0N]$ is bounded below by a positive
constant for all large $N$, by the upper and lower Chebyshev
bounds for $\sum_{p\le x}\log p$ and a sufficiently large fixed
integer $C_0$. Iterating makes this increment as large as desired.
Character orthogonality then forces the mass in the required class
to exceed the entire mass of the higher prime powers, since
$\sum_p\sum_{a\ge2}(\log p)/p^a<\infty$. This proves the stated
interval property with a fixed power of $C_0$.

For the lattice in Lemma~\ref{color} one can also get bounded
representatives directly from the lower bound on the shortest
kernel vector. An integer box of side $\asymp p^{1/D}$, with
small enough fixed coefficient, injects into $\F_p$. Its image
has size $\gg p$. By Cauchy--Davenport a bounded number of sums
of this image cover $\F_p$. Minimize squared length in each
residue class, breaking ties lexicographically on the displacement.
If $m$ is an integral midpoint of two minimizers and $v$ minimizes
in its class, adding $v-m$ to both endpoints changes the sum of
their squared lengths by $2(\|v\|^2-\|m\|^2)\le0$. Both changes
must vanish, and if $v\ne m$ the tie rule would improve both
endpoints. This proves the midpoint property. An offset used only
for writing nonnegative digits need not lie in the kernel if one
subtracts it again before evaluating the lift. All endpoint
differences cancel it.

\subsection{A schedule that uses each width uniformly}

Index the stages from zero. Write the state as $(\ell,s,a,r)$,
where $s=1$ or $2$, and put
\[
  h=s\ell,\quad d=a+1+r,\quad m=(a+1+2r)h .
\]
Below the cut $m$ take $as$ restricted digits of width $\ell$,
one free interval of width $h$, then $2r$ restricted digits of
width $h$, in order from the bottom. At and above $m$ all bits
are free. The delay $B(d)$ below is now a width threshold.
Start with $(\max(8,B(8)),1,7,0)$. For $a>0$ replace
$(a,r)$ by $(a-1,r+1)$. At $a=0$ the next state is
\[
 \begin{cases}
  (h,1,2d-1,0),& h\ge\max(2d,B(2d)),\\
  (h,2,d-1,0),&\text{otherwise}.
 \end{cases}
\]
This sweep runs from higher to lower positions. In the interior
the previous free band and the extra top band both become
restricted. At a reset, the old width-$h$ pieces are either
retained or are released before being paired. An old slot is
always a whole new restricted digit or is contained in the
new free band. The same holds for $[m,m+h)$. In particular, a
later cut never goes through an earlier restricted digit.

At every step $m_{j+1}=m_j+h_j$, $d_j\le\ell_j$,
$B(d_j)\le\ell_j$, and $h_j\le h_{j+1}\le2h_j$.
Since $m_j\le2h_j^2$, both widths tend to infinity. The resets
recur, so $d_j$ cannot stabilize. With $b_j=m_{j+2}$ and
$X_j=2^{b_j}$ we have
\[
 m_j+2h_j\le b_j\le m_j+3h_j,\qquad
 d_jh_j\le b_j<b_{j+1}\le3d_jh_j .
\]
In particular consecutive logarithms have ratio tending to one.

For a width $w$ let $Q=2^w$. The desired precision at level $d$
is $\epsilon_d=\tfrac14\exp(-2^{512d})$. For each fixed $d$,
Proposition~\ref{finite} eventually gives this accuracy with
cost bound $C_{\epsilon_d}\le\log\log Q$. At each width use the
largest eligible level at most $w$, with arbitrary defaults
before any level is eligible. This choice of level is uniform
over the test families. Delay the use of $d$ until all widths
$w\ge B(d)$ achieve at least this level. Further enlarge $B(d)$
so that $B(d)\ge64$ and for every $L\ge B(d)$
\[
 \begin{gathered}
 d\le\log\log L,\qquad (2\log L)^{32d}\le L,\\
 L\ge\max\{8A(2048d)^2,\ d((k+2)HG+G)\},\\
 A=1+1024c,\qquad k=2^{20}d+1,\qquad
 H=2k^2,\qquad G=2^{256d}.
 \end{gathered}
\]
All these conditions are eventual for fixed $d$. They precede
the choice of any error requested of the limiting representation
function. In stage $j$, $\log X_j\ge\ell_j$, as required.

Define the digit at position $x$ of width $w$ by recursion on $w$.
Supply the interval $[0,2^{\lfloor w/2\rfloor})$. For each
$0\le i,y<w^2$ read the bits of stage $i$ in $[x,x+w)$ in
increasing order. Insert a restricted digit at its starting
bit and skip its interior bits. Replace any unavailable
restriction of width $\ge w$ by a free digit of that width.
Set ordinary free bits at or above $y$ to zero. Intersect
the resulting set with $[0,Q)$. This rule is defined even for
misaligned auxiliary tests. For $w\ge64$ the budget is
$1+w^4\le(\log Q)^5$. For an actual earlier projection used
at stage $j$, one has $i,y\le b_j<w^2$ for all large $j$, since
$b_j\le 3d_jh_j$, $h_j\le2w$ and $d_j\le\log\log\log X_j$.
Its endpoints are old boundaries. All its restricted subdigits are strictly shorter unless the
slot itself has the same restriction, when \eqref{flat} applies.
Thus the supplied tests are the actual ones whenever needed,
and $y=0$ supplies the test with all free bits zero.

\subsection{Uniform estimates in one finite experiment}

For a finite horizon take all independent Bernoulli variables
up to and including the stages needed. If $M_j=2^{m_j}$, the key
of a supported integer $x$ is
\[
  (j,M_j\lfloor x/M_j\rfloor+\tau_j(x\bmod M_j)).
\]
Here $\tau_j$ replaces each restricted digit by its label,
encoded inside the same radix, and copies each free bit.
Unused keys may also be sampled. The weight of a key is
\eqref{sample}, evaluated at the original top. Appending a free
digit of radix $q$ changes the low code $u$ to $u+M_jv$,
where $v$ is the new digit. The encoded integer stays unchanged
by Euclidean division, as do the density and the sampling rule.
This permits a common cut in an adjacent pair without changing
the random experiment.

\paragraph{Same or adjacent stages.}
Let $i\le j\le i+1$, $M=M_j$, $d=d_i$, $L=\log X_j$,
$W=h_i\log2$, $\kappa=2^{h_i}$, $\epsilon=\epsilon_d$ and
$R=L/(512d)$. The number $z$ of common restrictions is at
most $16d$. Every column index is at least $\kappa$.
We have $L\le64dW$, $dW\le64L$, and
$P=(2\log L)^{16d}$ satisfies $P^2\le L$.
The total number of free bits charged on the two sides below
$M$ is at most $2h_i+h_j\le4h_i$. Thus two lists and one
zero flag per common digit, together with the free positions,
give at most $e^{64W}$ low records. There are at most $e^{64W}$
top sums as well. We pay $e^{128W}$ per carry for the actual
weighted tests and at most $e^{64L}$ for raw targets in the
equal-column case.

Here are explicit error and failure bounds for this schedule.
Use $A,k,H,G$ from the preceding subsection. For a desired
error $\eta L$ set
\[
 \beta=\min(1,\eta/20),\qquad \alpha=\beta/(2A),\qquad
 \gamma=\alpha\beta/8 .
\]
Only now take $i$ large enough that $A\le\beta d$ and
$8192\le\gamma d$. In the tests on different columns, for
each carry the mean is at most $AL$ and the contribution from
edges of multiplicity greater than one at most $z\epsilon AL$.
For one column pair
$\mu,\Delta\le e^{-R}$, and the sum of second factorial moments
is at most $3ALe^{-R}\le e^{-R/2}$. The two exponential
parameters for the truncated sums are $\alpha$ and $2G$.
In the second estimate it suffices that
$e^{2G}z\epsilon\le1/d$, which holds since $2^{512d}=G^2$.
This use of the precision replaces the last limit in \eqref{slow}.

Write $l=(1-\epsilon)^z$ and $u=(1+\epsilon)^z$. The
column comparison of Section~\ref{sec:near} uses weight ratios
at most $1+1/d$ and a bound $64cL$ for the ideal sums, including
the shifted targets. With
$F=kHG+2\beta L+Ge^{-R/2}$ the total error on success is at most
\[
 \big[u(1+1/d)^2-l+2u/\kappa\big]64cL
      +4F+P+2HG+e^{-R}\le20\beta L .
\]
The terms of $F$ account for discarded columns, the two
truncated sums and the change of their means. The last three
terms account for equal-column loops, other edges and the
product-weight sum. Using the edge tests with threshold $k$,
the probability that \emph{some} target exceeds the error
budget is at most
\[
 2e^{128W}\left(e^{-kR/2}+3e^{64W-kR}
       +2e^{-4\gamma L}+e^{-\beta L}\right)
       +3e^{64L-kR}\le e^{-\gamma L}.
\]
Here $kR\ge2048L$, $128W\le\gamma L$ and $8\gamma\le\beta\le1$,
so the left side is at most $17e^{-2\gamma L}$. We have
$\gamma L\ge\gamma d\ge8192$. The bound holds uniformly
in the finite horizon.

\paragraph{Earlier stages.}
Now take $d=d_j$, $L=\log X_j$ and $t=L^{1/100}$. The
cut separating the two ranges of earlier arguments is
$2^{\lfloor t^{80}/\log2\rfloor}$. If a later position
$[x,x+w)$ contains $e$ old restrictions from stage $i$, then
\[
 e\ell_i\le\min(m_i,x+w)-\min(m_i,x).
\]
Summing telescopes, so the old restrictions contribute at most
$4d$ factors of $\sqrt{\log L}$ even when many fit inside one
position. The coefficients in $(*)$ may be bounded by
$L^{27d}\le e^{t^{10}}$ and $(\log L)^{27d}\le t^5$,
respectively. The thresholds are uniform in $d\le\log\log L$.
For the large range $U\ge e^{4t^{80}/(9d)}$ and
$W_0/W\le e^{-L/(4d)}$. Indeed an earlier upper endpoint $2^y$
has $y\le3d_i h_i$ and at least $3h_i$ free bits. Also
$y\le m_{j+1}$, leaving a gap of at least $h_j$ bits to $b_j$.
For a position of width $w$, $b_j\le6dw$ gives
$L\ge\log Q\ge L/(6d)\ge t^{98}$ eventually. Thus
$T_Q\ge e^{t^{96}}$ and $2^{\lfloor w/2\rfloor}\ge e^{t^{80}}$.
The later free count is at least $e^{L/(4d)}$, so each
later key has probability at most $e^{-t^{90}}$.

After the summations, $\mu,\Delta\le e^{-t^{75}}$ in the large
range. In the short range the expected number of possible
selected later keys per target is at most $e^{-t^{85}}$.
Use thresholds $\lfloor t^{40}\rfloor+1$ for stars and
matchings and $\lfloor t^{20}\rfloor+1$ for the short range.
The success bound for the entire earlier contribution is
$2t^{25}+8t^{85}\le10L^{0.85}$, and the failure probability
after testing all targets is at most $X_j^{-2}$.
This fixed exponent suffices in place of the finer rate in
Section~\ref{sec:far}.

\subsection{One infinite set and the main term}

For stage $j+1$ combine the estimates for its self count,
its count against stage $j$ and its count against $[0,X_j)$.
For each fixed $\eta>0$ and all sufficiently large $j$, their
combined failure probability is at most $2^{-j}/4$ in every
experiment covering the required stages. For each $j$ take the
largest $r\le j$ for which this bound holds for $\eta=1/(r+1)$
and all finite horizons beyond $j$, ignoring a finite initial
segment. Then $r\to\infty$. For every $N$ there is a positive
integer set $A_N$ meeting all the resulting error budgets at
$J\le j<N$, since the total excluded probability is at most
$1/2$. Each budget for $j$ depends only on membership below
$X_{j+2}$, even though it covers all targets. Take the limit of
these sets along an ultrafilter containing the cofinite filter.
On each finite prefix its membership decisions agree
simultaneously with those of some $A_N$ with $N>j$.
This gives a single set meeting all the budgets for $j\ge J$.
The decomposition in Section~\ref{sec:tail} now applies pointwise.

The formal proof evaluates the main term by a discrete identity.
Let $u_0=1$ and $(x+1)u_{x+1}=(x+1/2)u_x$, so that
$u_x=4^{-x}\binom{2x}{x}$. Then
\[
 \sum_{0\le x<m} u_x=2mu_m,\qquad
 \sum_{x=0}^n u_x u_{n-x}=1,\qquad
 \pi n u_n^2\le1\le\pi(n+1)u_n^2 .
\]
The first identity telescopes. For the second, multiply the
convolution by $n$, split $n=x+(n-x)$ and apply the recurrence
on both sides to get $n$ times the previous convolution. The
bounds follow from Wallis' product.
For fixed integer $K\ge4$ put $m=\lfloor n/(K^2+1)\rfloor$.
When $m>0$, the two tails $x<m$ and $n-x<m$ each have mass at
most $2mu_m u_{n-m}\le2/K$. On the central part use
$w(x)\ge\sqrt{c\log(m+2)}\,u_x$. For the upper bound use
$w(x)\le\sqrt{c\log(n+2)}\,u_{x-1}$ for $1\le x<n$ and the
convolution at $n-2$. Hence for $n\ge K^2+1$
\[
 c\log(m+2)(1-4/K)
 \ \le\ \sum_{x=1}^{n-1}w(x)w(n-x)\ \le\ c\log(n+2).
\]
First let $n$ and then $K$ tend to infinity after division by
$\log n$. This also gives the required constant without
an improper Riemann sum.

\paragraph{Verification and data.}
The Lean declaration \texttt{Erdos66.prescribed\_ncard}
states Theorem~\ref{main} with an infinite set of strictly positive
integers. The equivalent formulation \texttt{Erdos66.prescribed\_sumRep} uses
the indicator convolution from \emph{Formal Conjectures}~\cite{fc}.
The lemma \texttt{Erdos66.sumRep\_eq\_ncard} identifies it with
the cardinality of the ordered pairs for every set and every sum.
Taking $c=1$ proves the original statement
\texttt{Erdos66.erdos\_66}. Both unordered conventions are also
formalized. The Lean proof uses the variants in this appendix.
The almost-sure formulation and sharper intermediate rates in the
main text are separate mathematical arguments.
The \href{https://github.com/F1Justin/MathLab/releases/tag/erdos-66-limit-v1.0.0}{source release}
and \href{https://doi.org/10.5281/zenodo.25121854}{Zenodo archive,
doi:10.5281/zenodo.25121854} contain the paper, the complete
Lean~4 project and the build record.

\paragraph{Contributions.}
Chengyi Fang directed the MathLab project, specified the verification
criteria and authorized release. OpenAI Codex agents developed the
mathematical argument, wrote and revised the manuscript, formalized
the results, audited the reasoning and ran the checks. The manuscript
is primarily AI-generated. No independent human verification of the
proof or external peer review is claimed.

\end{document}